\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[letterpaper,hmargin=1.08in,top=.97in,bottom=1in,headsep=.2in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{libertine}
\usepackage[libertine]{newtxmath}
\usepackage{microtype,booktabs,xcolor,enumitem}

\usepackage[colorlinks=true,linkcolor=teal,citecolor=teal,urlcolor=teal,
 pdfauthor={Josh Winters},pdftitle={Food webs that exclude invasion cycles}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\supp}{\operatorname{supp}}
\newcommand{\R}{\mathbb R}
\newcommand{\eps}{\varepsilon}
\allowdisplaybreaks[2]
\begin{document}
\title[Food webs that exclude invasion cycles]{Food webs that exclude invasion cycles}
\author{Deposited by Josh Winters}
\date{29 December 2026}
\subjclass[2020]{Primary 92D25; Secondary 05C05, 37C29}
\keywords{invasion graph, community assembly, Lotka--Volterra system, food web, bipartite tree}
\begin{abstract}
Which undirected food webs rule out a return to an earlier community
after a sequence of invasions? For self-limited predator--prey
Lotka--Volterra systems, this holds for every choice of directions and
parameters precisely when each component is a tree with at most two
vertices in one colour class. We prove the missing exclusion for
double brooms left open by Senge. Comparing the total effects of
changing leaves at a common reference level allows the connecting
species to disappear and return. The proof uses only nonpositive
growth of displaced species at the target. We also classify fixed
orientations of double stars and show exactly how the double-star criterion changes
when every consumer requires prey.
\end{abstract}
\maketitle

\section{The classification}

A feeding link has two effects of opposite sign. How much can the
locations of these links tell us about the order in which communities
can replace one another? A star with arbitrarily many species rules out
a cycle of replacements. A six-species path already permits one
\cite{S}. We give a test that needs just a graph traversal and two
counts per connected component.

Invasion graphs enter criteria for permanence \cite{HS}. Spaak and
Schreiber \cite{SS} raise the problem of finding food-web topologies
that force acyclicity. We work in the self-limited predator--prey
model of Senge \cite{S}. In particular, every interaction is pairwise,
and the intrinsic rates can have either sign. This restriction on the
interactions matters for the scope of the answer.

Let $x'_i=x_i r_i(x)$ with
$r_i(x)=b_i+(Ax)_i$, $b_i\in\R$ and $a_{ii}<0$. On each edge of a
finite simple graph $G$, $a_{ij}a_{ji}<0$, with $a_{ij}>0$ meaning that $i$
eats $j$. Both entries vanish for nonedges. A community is an $x\ge0$ with
$r_i(x)=0$ on $\supp x=\{i:x_i>0\}$. A strict arrow between distinct
communities requires
\[
 r_i(y)<0\quad(i\in\supp x\setminus\supp y),\qquad
 r_j(x)>0\quad(j\in\supp y\setminus\supp x).
\]
A weak arrow allows equality in both tests. A \emph{departure arrow}
$x\to y$ requires only the first test, with equality allowed. An arrow
may change several species.

\begin{theorem}\label{main}
Every choice of directions and parameters on $G$ has an acyclic departure
graph if each component is a tree with a colour class of size at most two.
Otherwise an open set of parameters for some orientation gives a strict
cycle with one entrant per step, every species present at least once and
$A+A^\top$ negative definite.
\end{theorem}

Here a colouring has two colours and adjacent vertices have different
colours. The count is local to each component. For instance a path
on five vertices has colour counts two and three. Adding a sixth
vertex at the end makes both counts three.

\paragraph{Relation to earlier results.}
Senge \cite[Theorems 1--4 and Section 8]{S} gives the constructions
on the existence side, excludes stars and once-subdivided stars, and
proves exclusions for several orientations of the double broom. This
last tree consists of two centres with a common neighbour and private
leaves. The remaining orientations include a centre with leaves on
both trophic sides. Our contribution to Theorem~\ref{main} is a
uniform exclusion, including those mixed cases. Section~\ref{adj}
instead fixes the directions when the centres are adjacent.

For a positive diagonal $H$ with $HA+A^\top H$ negative definite,
Bortolan et al.\ \cite[Theorem 3.2]{B} characterize connecting orbits by
strictly positive entry rates and nonpositive departure rates.
Consequently Theorem~\ref{main} gives the same classification for their
connection graph within this stable class. Our exclusion applies to a
larger arrow set and the examples satisfy both strict tests. A cycle in
these graphs describes replacements among equilibria. It makes no claim
of a periodic solution.

\paragraph{Proof idea.}
In a proposed cycle, eliminating permanent leaves leaves only leaves
that must depart. Fixing the identity of an influential leaf would be
too strong, since one may replace another while the connector is absent.
Instead evaluate the two groups of leaves at a fixed centre abundance.
A decrease in either total forces the centre to one particular side of
that level. The two sides are opposite. This permits a lower bound to
survive even during a long absence of the connector.

\section{Preparation}
A closed walk on a disconnected graph projects to closed walks on the
components, ignoring consecutive repeats. At least one is nonconstant.
On a tree multiply the rate rows by positive numbers to make opposite entries
negatives of one another, as in \cite{R,S}. This is possible by prescribing the multiplier
ratio across each edge and propagating from a root. Then multiply on the
left and right by the same positive diagonal matrix, setting its products
across edges to the reciprocals of the current edge magnitudes. The right
factor changes abundance coordinates. All signs and supports are preserved.
The rates are now
\[
 \beta-Dx+Kx,\qquad D=\mathrm{diag}(d_i)>0,\qquad K=-K^\top,\qquad
 |K_{ij}|=1\text{ on edges}.
\]
Every principal block of $D-K$ is invertible by its positive quadratic
form. In particular the support determines the community.

Within the family satisfying the colour bound, suppose a nonconstant closed walk exists and choose a counterexample tree
of minimal size. An unused vertex could be deleted. A leaf $\ell$ present
throughout could be eliminated by substituting
$x_\ell=(\beta_\ell+K_{\ell i}x_i)/d_\ell$ into its neighbour's rate.
This adds $1/d_\ell$ to the damping $d_i$ and changes $\beta_i$ by a
constant. The leaf is determined by the other coordinates, so the projected
walk is still nonconstant. Both reductions preserve the colour bound.
A lone species with a positive equilibrium has positive rate at zero and
cannot depart. Thus all vertices occur and every leaf varies in membership.

If both colour classes have at least two vertices, choose a class of size two. Its vertices have a common neighbour since
the path between them contains no other vertex of their colour. It is
unique since the graph is a tree. All remaining vertices are leaves
attached to one of the centres. The case of a one-vertex class is a star.

Denote the centres by $1,2$ and their common neighbour by $z$.
The walk will be written as a cyclic list of rows, one equilibrium per row.

\section{A fixed level on a branch}
Put $\theta=\beta_z$, $d=d_z$, $w=x_z$. For $i=1,2$ set
$\eps_i=K_{iz}$, $X_i=\eps_i x_i$ and $B_i=\eps_i\beta_i$.
Write $(a)_+=\max(0,a)$. The rate at $z$ is $\theta-X_1-X_2-dw$. Call branch $i$ positive when $\eps_i=1$
and negative when $\eps_i=-1$. Then respectively $X_i\ge0$ or $X_i\le0$. In a private leaf's rate write
$\sigma=\eps_iK_{i\ell}$, so $r_\ell=\beta_\ell-\sigma X_i-d_\ell x_\ell$.
For each row $u$ of the walk define the following functions, summing only over present private
leaves of this branch at that row,
\[
 P_u(s)=\sum_{\sigma=1}\frac{(\beta_\ell-s)_+}{d_\ell},\qquad
 N_u(s)=\sum_{\sigma=-1}\frac{(s+\beta_\ell)_+}{d_\ell},\qquad
 R_u(s)=d_i s-B_i+N_u(s).
\]
Here $P_u$ is nonincreasing and $R_u$ strictly increasing. At a present
centre, the signed rate balance is
\begin{equation}\label{balance}
 R_u(X_i)=w+P_u(X_i).
\end{equation}
If a positive centre has just left, $R_u(0)\ge w+P_u(0)$, and for
a departed negative centre the inequality reverses.

Call $h=\beta_\ell$ a $P$ threshold and $l=-\beta_\ell$ an $N$ threshold.
A $P$ leaf is present only below $h$, and can depart only to $X_i\ge h$.
An $N$ leaf is present only above $l$, and can depart only to $X_i\le l$.
Hence for any fixed level $s$, on a step $u\to v$,
\begin{equation}\label{drops}
 P_v(s)<P_u(s)\ \Longrightarrow\ X_i(v)>s,\qquad
 R_v(s)<R_u(s)\ \Longrightarrow\ X_i(v)<s.
\end{equation}
A decrease requires losing a leaf that contributed positively at that
level. At departure of the largest $h$ no $P$ leaf remains. At departure
of the smallest $l$ no $N$ leaf remains.

\begin{lemma}\label{lower}
Every row satisfies $X_i\ge B_i/d_i$. A negative branch has $B_i<0$.
A positive centre may depart only from a row with $w>0$, and then the
target satisfies $w\le-B_i$. A negative centre may depart only to $w>0$.
\end{lemma}
\begin{proof}
If $N$ leaves exist, use the departure of the smallest $l$. In the target
$X_i\le l$ and there is no $N$ leaf. On a negative branch $l<0$ by
occurrence, so the centre is present. On a positive branch $l\ge0$ by
departure, so the centre was present in the source and is present or
departing. In either case $d_i l\ge B_i$. In a row with any $N$ leaf present we have $X_i>l$, proving the bound there. At a present centre without $N$
use \eqref{balance}. In particular $B_i<0$ on a negative branch since
the centre occurs. At a positive centre's departure $N(0)=0$, so
$w\le-B_i$. This also proves the lower bound at absent centres.

If a positive centre leaves from $w=0$, its positive source abundance
gives $B_i+P(0)>0$. By \eqref{drops} this sum cannot fall at departure,
a contradiction. For a negative centre $P(0)=0$, since $h\le0$ for every
varying $P$ leaf by its departure. Thus at a loss $w\ge -B_i+N(0)>0$.
\end{proof}

For a star set $\eps_i=1$ at the centre and use a single positive branch with $w=0$. The same proof gives
the lower bound. If any $P$ leaf exists its largest threshold must exceed
$B_i/d_i$ by occurrence. At its departure the centre is positive, no $P$
leaf remains, and \eqref{balance} gives $X_i\le B_i/d_i$, a contradiction.
Without $P$ the lower bound and balance prevent any positive $N$
contribution. This disposes of stars.

\section{The common comparison level}
Define $F_i(q)=(B_i+q)/d_i$ on a positive branch and
$F_i(q)=\min(0,(B_i+q)/d_i)$ on a negative branch. Let $t$ be the
maximum of zero and these numbers over both branches:
\begin{itemize}
\item $d_i h_{\max}-B_i$ when $P$ leaves exist,
\item $-B_i$ for every positive branch, and for a negative branch if the
centre ever goes missing.
\end{itemize}
For $q\ge t$, $w\le q$ implies $X_i\le F_i(q)$.
Indeed an abundance above this bound at a present centre would have no
$P$ contribution and would violate \eqref{balance}. At an absent centre
the second requirement suffices. For $j\ne i$ put
\[
 s_i(q)=\theta-dq-F_j(q).
\]
This function is continuous, strictly decreasing and tends to $-\infty$.
If $z$ is present and $w\le q$, then $X_i\ge s_i(q)$, strictly when $w<q$.
The same weak bound holds when $z$ has just left since then
$X_1+X_2\ge\theta$.

\begin{lemma}\label{barrier}
Fix $q\ge t$ such that every row containing $z$ satisfies $X_i\ge s_i(q)$
for both branches. On a branch with $s_i(q)<F_i(q)$, no such row can
attain equality $X_i=s_i(q)$.
\end{lemma}
\begin{proof}
Write $s=s_i(q)$ and suppose equality occurs. Then $w\ge q$.
A positive centre must be present throughout the walk. Otherwise at its
departure $w\le-B_i<q$, since $F_i(q)>s\ge0$. The source contains $z$ by
Lemma~\ref{lower}. Since $q>-B_i\ge w\ge0$, even if $z$ just left,
$X_i\ge\theta-F_j(q)>s$. With $z$ present, $w<q$ also gives $X_i>s$.
Both contradict $X_i=0\le s$.
On a negative branch $s<0$, so the centre is present in the attaining row.

At this row $R(s)\ge q$ by \eqref{balance}. Also $d_i s-B_i<q$.
We propagate the following two properties around the entire walk:
\begin{enumerate}
\item The centre is present and $R(s)\ge q$.
\item When $z$ is absent, also $P(s)\ge q$.
\end{enumerate}
On a step to a row with $z$, $X_i\ge s$ prevents a drop in $R(s)$.
A departing negative centre would require $w\ge R(0)>R(s)\ge q$ in the
target. Since it is sometimes absent, $F_i(q)=0$, so the other branch
would have $X_j=\theta-dw<\theta-dq=s_j(q)$, a contradiction.

On a step where $z$ leaves, again $X_i\ge s$ and the centre stays. Thus
$R(s)\ge q$ and $P(s)\ge P(X_i)=R(X_i)\ge R(s)$.
Inside an interval without $z$ the centre stays by Lemma~\ref{lower}.
If $P(s)$ drops, then $X_i>s$, so $R(s)$ cannot drop. In the target
$P(s)\ge P(X_i)=R(X_i)>R(s)\ge q$. If $R(s)$ drops then $X_i<s$,
so $P(s)$ cannot drop, and $R(s)>R(X_i)=P(X_i)\ge P(s)\ge q$.
This exhausts the steps.

Thus $N(s)>0$ everywhere. But the smallest-$l$ leaf has a departure
that clears every $N$ leaf, a contradiction.
\end{proof}

By occurrence of $z$ and Lemma~\ref{lower}, $\theta>\sum_i B_i/d_i$.
There is a unique positive root $p$ of $dp+F_1(p)+F_2(p)=\theta$.
Put $q_0=\max(t,p)$. Take the least $q\ge q_0$ such that $X_i\ge s_i(q)$
on every row containing $z$ for both $i$. This exists by continuity and
finiteness. If $q>q_0$ some bound is attained and $s_i(q)<F_i(q)$,
contradicting Lemma~\ref{barrier}. Thus both bounds hold at $q_0$.

If $q_0=p$, $z$ cannot leave, since its departure would require
$\theta\le F_1(p)+F_2(p)$. In its presence $X_i\ge F_i(p)$ gives
$w\le p$, hence equality throughout. At constant centre values no
private leaf can leave. This rules out the cycle.

If $q_0=t>p$, choose a requirement attaining $t$. For the largest $P$
threshold, take its departure. When the centre stays present in the
target, $X_i\ge h_{\max}=F_i(t)$ and $w\ge t$ by balance without $P$.
An absent centre must be on a negative branch, since occurrence on a
positive one requires $h_{\max}>0$. Then $t\ge-B_i$ forces
$h_{\max}=0$. In this tie use the centre's own departure. For $t=-B_i$
on a negative branch the centre's departure gives $w\ge t$ and
$X_i=0=F_i(t)$. For $t=-B_i$ on a positive branch all $P$ thresholds
are at most zero, so take any occurrence of the centre, with $w>t$.
In every case $X_i\ge F_i(t)$ and $w\ge t>0$. Consequently
$X_j\le s_j(t)$ and equality is forced. This contradicts
Lemma~\ref{barrier} on the other branch and proves the exclusion.

\section{The converse}
If a component contains an undirected cycle, orient it so each successive
vertex eats the preceding one, including the last-to-first step. Set the
corresponding skew magnitudes to one. Set all damping and growth rates to
$1/2$, with arbitrary positive skew magnitudes on remaining edges. The
singletons have abundance one. Along each step the next species has rate
$3/2$ at the source and the previous one has rate $-1/2$ at the target.

A tree of diameter at least five contains a six-vertex path. At diameter
three a tree is a double star, and if both colour classes have at least
three vertices, both centres have at least two private leaves. This gives
the shape H below. At diameter four, root the tree at its middle vertex.
Its degree must be at least three by the colour bound, and at least two
of its neighbours have further neighbours. This gives shape S. Smaller
diameters are stars or singletons.

For the path use consecutive labels from 0 to 5. For H the
edge set is $\{01,02,03,14,15\}$ and for S it is
$\{01,02,03,14,25\}$, with $ij$ denoting the pair $\{i,j\}$.

Here are Senge's three examples \cite[Section 2]{S} with all rates
multiplied by ten. Use $A=-D+K$ with $K$ skew, specifying the positive
entries as $ij:k$ for $K_{ij}=k$. A string such as 1234 denotes a support.
The last support returns to the first.
\begin{description}[leftmargin=1.3cm,style=nextline]
\item[Path] $D=\mathrm{diag}(1,10,1,1,10,1)$, $b=10(-1,4,-2,-1,6,-2)$.
Positive entries $01:10,\ 21:10,\ 23:10,\ 34:10,\ 54:10$.
Walk $1234\to1245\to0145\to0134\to1234$.
\item[H] $D=I$, $b=10(-3,4,2,-1,-1,3)$.
Positive entries $01:30,\ 02:10,\ 30:10,\ 41:20,\ 15:20$.
Walk $02\to025\to015\to013\to14\to124\to02$.
\item[S] $D=I$, $b=10(-3,14,3,-1,-1,11)$.
Positive entries $01:30,\ 02:10,\ 30:10,\ 41:20,\ 25:30$.
Walk $013\to14\to124\to0124\to025\to023\to013$.
\end{description}
For each support $U$, solve $x_U=(D-K)_{UU}^{-1} b_U$ and set the
remaining coordinates to zero. Direct substitution gives the following
minimum margins over each walk, obtained by rational elimination.
\begin{center}
\begin{tabular}{lrrr}\toprule
& Present abundance & Entrant rate & Negative of leaver rate\\\midrule
Path & $164/221$ & $130/11$ & $570/221$ \\
H & $240/401$ & $20$ & $8770/1001$ \\
S & $26240/41401$ & $30$ & $1830/401$ \\
\bottomrule\end{tabular}
\end{center}
Each step has one entrant. To include every remaining vertex, first
decouple it, give it growth and damping one and keep it at abundance one
on every row. Now restore all omitted interactions with small nonzero
skew coefficients of either orientation. For the singleton construction
on a cycle, start with only the cycle edges on its vertices. Every support
matrix is invertible by its negative definite symmetric part. Consequently
the finitely many positive abundances and strict margins persist by
continuity, as does negative definiteness, even under small independent
changes of the two coefficients on each edge. This proves
Theorem~\ref{main}.

\section{Two adjacent centres}\label{adj}

An oriented double star has adjacent centres $x,y$ and private leaves
at both centres. Let $x$ eat $y$. A centre is \emph{mixed} if it has
both a private prey and a private predator. Call the model
\emph{prey-dependent} if $b_i\le0$ whenever species $i$ eats another
species. A positive consumer must then have some listed food present.

\begin{theorem}\label{double}
A strict cycle is possible for some parameters exactly when both centres
are mixed. In the prey-dependent model the additional necessary and
sufficient condition is that $y$ have at least two private prey.
In both statements failure of the criterion excludes every departure cycle.
\end{theorem}

\begin{proof}
First allow arbitrary growth. Use the earlier normalization and eliminate
unused and permanent leaves. A centre absent throughout would leave a star
and isolated vertices. Hence both centres occur. If a centre now has no
leaves, the remaining tree is a star. We use $x,y$ also for abundances.
With $P$ summing prey contributions and $N$ predator contributions as for
a positive branch, the two rates are
\[
 B-dx+y+P_x(x)-N_x(x),\qquad C-ey-x+P_y(y)-N_y(y).
\]
The functions depend on the current row. All remaining leaves vary, so
prey thresholds are positive and predator thresholds nonnegative.
Let $a=(B+b)_+/d$, $b=(C-a)_+/e$. Substitution gives a continuous,
nonincreasing, bounded map from $[0,\infty)$ to itself with a unique
fixed point.

Consider either centre $u$ with intercept $B_u$, damping $d_u$, input
$f=y$ or $-x$, and reference values $u_0,f_0$ from $(a,b)$.
If $u>u_0$ somewhere, there is a row with $u>u_0$, no private prey
present and $f>f_0$. Indeed, if prey contribute at the first row, take
the target of departure of a largest-threshold prey. Otherwise use that
row itself. Balance gives $B_u+f\ge d_u u>B_u+f_0$.

Likewise, if $u<u_0$ somewhere, there is a row with $u<u_0$, no private
predator present and $f<f_0$. At zero use a departure of the centre,
where $N_u(0)=0$. At a positive low value with predators present take
the departure of a smallest-threshold predator. In that step the centre
was positive at source and is present or departing at target. At a
positive low value without predators use that row. In all cases
$B_u+f\le d_u u<B_u+f_0$.

If both centres were constant, no varying leaf could depart. Hence
at least one of the following deviations occurs, and the implications
between existence statements give all four:
\[
 x>a\ \Longrightarrow\ y>b\ \Longrightarrow\ x<a\
 \Longrightarrow\ y<b\ \Longrightarrow\ x>a .
\]
In particular $a,b>0$, $B=da-b$ and $C=eb+a$. Each implication has a
witness with both inequalities in one row. In the first witness the
balance of $y$ requires private prey at $y$. In the fourth the balance
of $x$ requires private prey at $x$. The second has $y>b$ without prey
at $y$ and $x<a$. If $x>0$ it needs a private predator. The third has
$x<a$ without predators at $x$ and $y<b$. If $y>0$ it needs a private
predator. We exclude the two possible absences.

At departure of $x$, $B+y\le0$, so $y<b$. Here $y$ is present.
It cannot depart with $x=0$ since $C>0$ and $N_y(0)=0$. If already absent,
the source gives $B+P_x(0)>0$, which cannot fall at a target with $x=0$.
Thus $y$ stays present throughout the absence of $x$. Initially
$N_y(b)\ge N_y(y)=C-ey+P_y(y)>a$. A drop requires $y<b$ and renews the
same inequality. Hence $y>b$ with no prey is impossible during this
absence, since it would give $N_y(b)\le N_y(y)=C-ey<a$.

At departure of $y$, $x\ge C>a$. The positive $x$ stays present while
$y$ is absent by the preceding source argument. Initially
$P_x(a)\ge P_x(x)=dx-B+N_x(x)>b$, and a drop requires $x>a$ and renews
the bound. Thus $x<a$ without predators is impossible, since then
$P_x(a)\le P_x(x)=dx-B<b$. This proves necessity. For sufficiency use
the H example with one leaf of each kind at each centre and keep any
others absent.

Now impose prey dependence on the original system. If $y$ has just one
prey $p$, then occurrence of $p$ implies $b_p>0$. At departure of $p$,
$y$ would have no food, so $y=0$ and the rate of $p$ is positive.
Thus $p$ is unused or always present. Deleting or eliminating it leaves
$y$ unmixed. The unrestricted result applies even if elimination changed
the sign of the intercept.

Conversely label $x=0,y=1$ and use the directions of H above. Give each
edge skew magnitude ten, unit damping and growth vector
$(-3,3,3,-2,-3,4)$. The supports
\[
 012\longrightarrow 015\longrightarrow 013\longrightarrow 014
 \longrightarrow 012
\]
give a strict cycle by the same substitution as above.
Add leaf 6 eaten by 1 with skew magnitude one, damping two and growth
1000. Change damping at 1 to $1/2$ and its growth to $3-500$.
Set $x_6=(1000-x_1)/2$ throughout. This is positive since the original
abundance norm is bounded by the growth vector norm by skew symmetry.
Substitution preserves every old rate. All consumers now have negative
growth and all basal species positive growth. Additional leaves can stay
absent with the prescribed directions and appropriate growth signs.
\end{proof}

With $m,n$ labelled private leaves at $x,y$ respectively and central
direction fixed, the two counts of orientations permitting cycles are
$(2^m-2)(2^n-2)$ and $(2^m-2)(2^n-n-2)$ for $m\ge1,n\ge2$.
The second count removes the $n$ singleton choices of prey at $y$.
For $n=1$ both counts are zero since $y$ cannot be mixed.
In particular H itself ceases to admit a cycle under prey dependence.

The colour test forgets orientations. Theorem~\ref{double} illustrates
how much can be lost even at diameter three. Determining the admissible
directions for general trees remains open here. The companion paper
\emph{Feeding directions and invasion cycles on paths} treats a different
family by comparing abundances at the ends of directed segments.

\section*{Research disclosure}
OpenAI Codex developed the mathematical arguments, wrote the verification
code and prepared this manuscript. Claude Opus 5.6 and Fable 5.2 reviewed
earlier material. The reviewers suggested clarifications to the comparison
argument and an extension to prey-dependent double stars. A separate
Lean check covers conditional propagation lemmas. The full proof is
analytic, with the small examples checked by exact rational arithmetic.
 This work is entirely AI-generated. No human authorship, understanding or verification is claimed. Josh Winters accepts responsibility for the deposit.

\end{document}